\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,xcolor,fancyhdr}
\usepackage[margin=26mm,top=27mm,bottom=28mm,headheight=15pt]{geometry}
\definecolor{sea}{HTML}{006766}
\definecolor{ink}{HTML}{162E43}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfauthor={Tuomas Peronvuo},pdftitle={Cover time is at least twice Kemeny's constant}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\1}{\mathbf 1}
\newcommand{\law}{\operatorname{Law}}
\newcommand{\tv}{d_{\mathrm{TV}}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{empty}
\noindent{\color{sea}\sffamily\bfseries PROBABILITY AND MARKOV CHAINS \hfill 26 DECEMBER 2026}
\par\vspace{7mm}
\noindent{\LARGE\bfseries\color{ink} Cover time is at least twice\\[3pt]
Kemeny's constant\par}
\vspace{3mm}
\noindent{\large\color{sea} A sharp inequality, its inverse theorem and the limiting dynamics\par}
\vspace{2mm}
\noindent{\sffamily\normalsize\color{ink}\textbf{Tuomas Peronvuo}\quad{\color{sea}Independent Researcher}\par}
\vspace{2.5mm}
\noindent\textbf{Abstract.}
Let $C$ be the cover time of any finite irreducible Markov chain started
in stationarity, with the initial state already visited. Let $K$ be the mean
time to an independent stationary target, using zero for an immediate hit.
We prove $\E_\pi C\ge 2K$, with equality exactly for a directed cycle
with a common holding probability. Within the reversible class the
factor remains optimal at every order. For this class we give
an if and only if criterion for approaching equality, with no restriction
on stationary weights, holding, periodicity or graph structure. Along
every extremizing reversible sequence the normalized resistance metric
approaches a subset of an interval, the stationary mass splits equally between its ends,
and a single mode accounts for asymptotically the entire inverse trace.
The heat kernel divided by stationary mass converges uniformly at every
positive multiple of $K$ to an explicit rank-two expression. The Poissonized cover time on scale $2K$ has an exponential limit. Weighted trees can have the same limiting kernel
with an unbounded cover ratio. A separate construction disproves the
corresponding complete-graph excess comparison at every order $n\ge5$. The proofs use a weighted discovery order, an enclosing
ball in resistance space and a coupling of reversed successful excursions.

\section{The comparison and its scope}
Let $P$ be an irreducible transition matrix on $V$ with $n\ge2$ states
and stationary probability $\pi$. Write $T_j=\inf\{k\ge 0:X_k=j\}$,
$C_B=\max_{j\in B} T_j$, $C=C_V$ and $H_{ij}=\E_i T_j$. Set
\[
 K=\sum_j\pi_j H_{ij}=\sum_{\ell=2}^n\frac1{\lambda_\ell},
 \qquad R_{ij}=H_{ij}+H_{ji},\qquad D=\max_{i,j}R_{ij},
\]
where the spectral expression is used for reversible chains, with
$0=\lambda_1<\lambda_2\le\cdots\le\lambda_n$ the eigenvalues of $I-P$.

\begin{thm}[Stationary cover time]\label{directed}
Let $P$ be any finite irreducible transition matrix with $n\ge2$,
and use the stationary initial law. Then
\[
           \boxed{\quad \E_\pi C\ge 2\sum_j\pi_j H_{ij}=2K.\quad}
\]
Equality holds exactly when $P=(1-\alpha)I+\alpha S$ with
$0<\alpha\le1$ and $S$ a permutation matrix consisting of one cycle.
\end{thm}
For reversible chains equality thus requires two states with equal
stationary mass. Theorem~\ref{main} gives sharpness at every fixed order even with reversibility. Sections~\ref{general} and~\ref{sec:rank}
give two independent routes to the inequality. The first uses a
minimum over charging laws. The second retains enough information
to characterize near equality in the reversible class.

\newpage
\subsection{The inverse problem for reversible chains}
\begin{thm}[Reversible case]\label{main}
For a finite irreducible reversible chain we have $\E_\pi C\ge2K$.
Equality holds exactly for two states of equal stationary mass.
For each fixed $n\ge 2$ the infimum of $\E_\pi C/K$ is $2$.
\end{thm}

Assume reversibility. Choose any ordered pair $a,b$ attaining $D$. Define
\begin{equation}\label{coordinates}
 f_i=\PP_i(T_b<T_a)=\frac{D+R_{ai}-R_{bi}}{2D},\quad
 U=\{i:f_i\le 1/2\},\quad W=V\setminus U .
\end{equation}
Define two probabilities from ordinary walks started at the endpoints,
\[
 p_a=\PP_a(C_U>T_b),\qquad p_b=\PP_b(C_W>T_a),\qquad p=p_a+p_b.
\]
Only the starting side must be covered before the opposite endpoint is
reached. Put
\[
 \delta=\frac{\E_\pi C-2K}{D},\qquad q=\frac{4K}{D}-1.
\]
\begin{thm}[Characterization of near equality]\label{inverse}
For any sequence of finite irreducible reversible chains of orders at
least two, the following are equivalent.
\begin{enumerate}
\item $\E_\pi C/(2K)\to 1$.
\item $q\to0$ and $p\to0$ for some choice of diameters.
\item $q\to0$ and $p\to0$ for every choice of diameters.
\end{enumerate}
In fact the following inequalities hold for every choice of $a,b$,
\[
 |q|\le 288\delta,\qquad p\le 200000\delta.
\]
In the opposite direction, for $p<1$,
\begin{equation}\label{converse}
 \delta\le |q|+2p+\frac{3p}{1-p}.
\end{equation}
\end{thm}
The criterion only involves two stopped experiments and the commute
matrix. It does not involve the time taken to make up missed visits.
A reversed excursion gives the required control of that time.

\begin{thm}[Dynamics at near equality]\label{dynamics}
Under the equivalent conditions of Theorem~\ref{inverse},
\begin{align}
 &\sup_{i,j}\left|R_{ij}/D-|f_i-f_j|\right|\to0,\qquad
 \law_\pi(f)\ \Longrightarrow\ \tfrac12(\delta_0+\delta_1), \label{geom}\\
 &\lambda_2^{-1}\sim K\sim D/4,\qquad
 \sum_{\ell=3}^n\lambda_\ell^{-1}=o(K).
\end{align}
For $P_t=\exp[-t(I-P)]$, every fixed $c>0$ satisfies
\begin{equation}\label{heat}
 \sup_{s\ge c}\ \sup_{i,j}
 \left|\frac{P_{sK}(i,j)}{\pi_j}-1-e^{-s}(1-2f_i)(1-2f_j)\right|\to0.
\end{equation}
For the rate-one Poissonized chain from $\pi$,
$C^{\rm ct}/(2K)\Rightarrow{\rm Exp}(1)$. The same convergence holds
in steps if $K\to\infty$.
\end{thm}

\subsection{Relation to the problem of Aldous and Fill}
Write $\mathcal H_m=\sum_{j=1}^m1/j$. Open Problem 6.30 of
Aldous and Fill \cite{AF} asks whether
\begin{equation}\label{af}
                  \E_\pi C\ge (n-1)\mathcal H_{n-1}
\end{equation}
for every reversible chain. The right side is the stationary mean for
simple random walk on the complete graph. Theorem~\ref{main} proves
\eqref{af} strictly for $n>2$ whenever
$K\ge (n-1)\mathcal H_{n-1}/2$. On the complete graph itself
$K=(n-1)^2/n$, so our comparison alone falls short of \eqref{af} for
$n>2$. Section~\ref{sec:rank} gives an additional logarithmic bound
and a stronger comparison for certain contact sets. Section~\ref{obstruction} rules out
a stronger inequality comparing the two excesses over the complete
graph, even for chains without holding. The general order-only
inequality remains unresolved here.

The closest sources for the method are Goel's network minimization
and order identity \cite{Goel}, Long's grounded inverse formula
\cite{Long}, and Aquila's use of the first and last laws \cite{Aquila}.
Goel proves a sharp leading asymptotic and several exact cases of
\eqref{af}. Aquila's preprint states the exact inequality for $n\le36$
and $\log n\ge2000$. We do not rely on either range in the proofs.
The geometry of resistance embeddings and their circumcentres has
a substantial literature, including \cite{DL}.

For the reversible stability theorem the change of objective is important. We minimize the difference
between cover cost and twice a resistance variance while holding the
network fixed. Its optimizer is obtained by a geometric series in the
last-discovery matrix. With this choice the endpoint error in the
weighted order identity cancels. A deterministic integral then controls
every order. The inverse theorem uses a different ingredient, namely
the distribution of successful paths between two extreme states.

\section{A proof for all finite chains}\label{general}
We prove Theorem~\ref{directed} without the geometric estimates.

\subsection{Two clocks with opposite directions}
Here $L=\operatorname{diag}(\pi)(I-P)$ need only have zero row and column
sums and nonpositive off-diagonal entries. Use generators $-L$ and
$-L^T$ for the forward and backward network walks. For any probability
$w$ use the same charges $w_i$ for both. In either direction write
$H^w_{ij}$ for the expected charge from $i$ to $j$ and
$g_j=\sum_i w_i H^w_{ij}$. Write $G$ for the forward matrix of expected
occupations before cover, with the starting site indexing rows. For a nonempty $J$ let $Z_J$ be the inverse of the principal submatrix of $L$
off $J$, padded with zeros on $J$. Put $Z_V=0$. These grounded inverses
exist because the finite irreducible process killed at $J$ has finite
mean lifetime. The first-step equations $Lh=w$ off $J$ with $h=0$
on $J$ give $Z_Jw$ for the mean charge to $J$. Inclusion-exclusion
for the maximum of hitting times gives
\[
 G=\sum_{J\ne\emptyset}(-1)^{|J|+1}Z_J,\qquad
 g_j=w^T Z_{\{j\}}w .
\]
Thus the backward cover matrix is $G^T$ and its $g$ is the same.
For $w=\pi$ the first-step system is precisely that for mean hitting
times in steps after multiplication by $\operatorname{diag}(\pi)$.

Let $A$ be the inverse of $L$ on $\1^\perp$, extended to be zero on
constants. Since $L H^w_{\cdot j}=w-e_j$ and $H^w_{jj}=0$,
\begin{equation}\label{directhit}
 H^w_{ij}=(e_i-e_j)^TA(w-e_j).
\end{equation}
Write $K(w)=\sum_j w_j H^w_{ij}$ and $\Gamma(w)=w^TGw$.
The sum defining $K(w)$ is independent of $i$
because the term with $e_i$ averages to zero. The commute matrix is the same for all $w$ and both directions,
\[
 R_{ij}=(e_i-e_j)^TA(e_i-e_j),\qquad
 K(w)=\tfrac12w^TRw,\qquad Rw=K(w)\1+g.
\]
On nonzero contrasts this gives strict conditional negative definiteness,
\begin{equation}\label{negative}
 x^TRx=-2x^TAx<0\qquad (x\ne0,\ \1^Tx=0).
\end{equation}
In fact $y=Ax\ne0$ is centered and $x^TAx=y^TLy>0$ by connectedness
of the symmetrized network.

\subsection{The ordering inequality}
Let $B=\supp w$. For either walk started at $i\in B$, let $J_*$ be
the actual last discovery in $B$. We claim
\begin{equation}\label{lastineq}
             \E_i C_B^w\ge K(w)+\E_i g_{J_*},
\end{equation}
where $C_B^w$ denotes charge through the cover of $B$. In particular this holds
for a singleton $B$. The point of the following proof is to avoid
conditioning on the future identity of the last site.

List $B$ in reverse discovery order $i_1,\ldots,i_m$. Write
$b_j=w_{i_j}$ and $s_j=\sum_{\ell\le j}b_\ell$.
For any numbers $t_1,\ldots,t_m$,
\begin{equation}\label{tel}
 t_1-\sum_j b_j t_j=
       \sum_{j=2}^m\frac{b_j}{s_js_{j-1}}\sum_{\ell<j}b_\ell(t_\ell-t_j).
\end{equation}
This telescopes the successive prefix averages. Apply it to the charges
at discovery. At each discovery the remaining set is known, so the
strong Markov property applies to the whole inner sum. We obtain
\[
 \E_i C_B^w-K(w)=
 \E_i \sum_{j=2}^m\frac{b_j}{s_js_{j-1}}
                 \sum_{\ell<j}b_\ell H^w_{i_j i_\ell}.
\]
Only now fix the realized order. The triangle inequality implies
$H^w_{i_j i_\ell}\ge H^w_{i_j i_1}-H^w_{i_\ell i_1}$.
Apply \eqref{tel} with $t_j=-H^w_{i_j i_1}$. The resulting lower
bound inside the expectation is $\sum_j b_j H^w_{i_j i_1}=g_{i_1}$.
This proves \eqref{lastineq}. All weights of the triangle slacks are
strictly positive for distinct indices in the sum.

\subsection{A minimum on the probability simplex}
Set $F=(G+G^T)/2-R$. The quantity to be bounded below is
\[
                   w^TFw=\Gamma(w)-2K(w).
\]
Choose a minimizer $w$ on the closed simplex, and put $B=\supp w$.
Variations between any two positive coordinates show that $(Fw)_i$
is constant on $B$, equal to $w^TFw$. Select $i\in B$ minimizing
$g_i$ on $B$. Apply \eqref{lastineq} in each direction and use that
covering the whole space costs at least as much as covering $B$.
For this $i$ we obtain
\[
 (Gw)_i\ge K(w)+g_i,\qquad (G^Tw)_i\ge K(w)+g_i .
\]
Since $(Rw)_i=K(w)+g_i$, we have $w^TFw=(Fw)_i\ge0$.
This proves the inequality on the entire simplex, in particular at
$\pi$. No convexity assumption on $F$ is required.

\subsection{Rigidity of the directed equality case}
Suppose equality holds at $w=\pi$. This is an interior minimizer,
so $Fw=0$. Let $M$ be the set of global minima of $g$. For each
$i\in M$ the preceding inequalities must be equalities in both
directions. In the forward walk every possible last site from $i$
belongs to $M$, and every triangle slack used in \eqref{lastineq}
vanishes on every order of positive probability.

Fix such a start $i$ and possible last site $j$. For any $x\ne i,j$
the term involving the start, $x$ and $j$ gives
\[
 H_{ix}+H_{xj}-H_{ij}
          =\PP_i(T_j<T_x)(H_{jx}+H_{xj})=0 .
\]
The identity follows by stopping at the first of $x,j$. All charges
are positive here, so every path from $i$ to $j$ must visit each
$x$. A shortest directed path to $j$ is therefore Hamiltonian.
Along it the distances in numbers of edges from $i$ take every value
$0,\ldots,n-1$, each exactly once. An edge can increase this distance
by at most one. There is a unique discovery order from $i$ and its
last point is $j$. This reasoning includes $n=2$. In particular
$|M|\ge2$.

From each $i\in M$ the next distinct member of $M$ is deterministic.
These successors form a single cycle on $M$, because the trace of an
irreducible chain on $M$ is irreducible. If $|M|=2$, say $M=\{i,j\}$,
every site $x$ is mandatory on paths in both directions between $i$
and $j$. Hence $R_{ix}+R_{xj}=R_{ij}$. For $z=(e_i+e_j)/2$ this gives
$Rz=(R_{ij}/2)\1$. If $w\ne z$, \eqref{negative} implies
$w^TRw<z^TRz=z^TRw$, contradicting minimality of $(Rw)_i,(Rw)_j$
among the coordinates of $Rw$. Thus $n=2$ in this case.

Suppose $|M|\ge3$. Choose a simple directed path for each successor
step, with no internal member of $M$. Two different such paths cannot
share a point outside $M$. If two paths share such a point, splice
the first prefix to the second suffix. Unless the second destination
is the first start this gives a different next member of $M$.
Splicing in the opposite order deals with the exception, since two
different steps of a cycle of length at least three cannot reverse
one another. On the other hand, concatenating any $|M|-1$ consecutive
chosen paths must visit every vertex. Its final member of $M$ is the
last member of $M$ in the deterministic discovery order, hence also
the last site of the whole graph. Each path is omitted by one of
these concatenations. A vertex outside $M$ would therefore have to
lie on at least two chosen paths, a contradiction.

We conclude that $M=V$. Each vertex has exactly one outgoing neighbor
apart from itself, and irreducibility makes these edges a single cycle.
Writing $s(i)$ for the successor and $\alpha_i=P_{i,s(i)}$, stationarity
gives $\pi_i\alpha_i=\rho$ constant. From every start other than $s(i)$,
the mean time to $s(i)$ exceeds that to $i$ by $1/\alpha_i$.
A whole circuit takes mean $\sum_x1/\alpha_x=1/\rho$, so
\[
               g_{s(i)}-g_i=(\pi_i-\pi_{s(i)})/\rho.
\]
Constancy of $g$ forces uniform $\pi$ and a common $\alpha_i=\alpha$.
Conversely such a cycle has mean cover time $(n-1)/\alpha$ and
$K=(n-1)/(2\alpha)$. This proves Theorem~\ref{directed}. \hfill$\square$

\section{Resistance and the charged walk}\label{sec:network}
From here on we assume reversibility. A connected network has symmetric conductances $c_{ij}\ge0$ for $i\ne j$,
Laplacian $L$ with $L_{ij}=-c_{ij}$ off the diagonal and $L\1=0$.
Let $A=L^+$ be the Moore--Penrose inverse. The Euclidean points
$y_i=A^{1/2}e_i$ are affinely independent, since $A$ is strictly positive
on contrasts $\1^\perp$. We allow common translations of these points.
Define $R_{ij}=\norm{y_i-y_j}^2$ for the network. For any probability
column $w$, set
\begin{equation}\label{variance}
 v_w=\sum_i w_i y_i,\qquad K(w)=\sum_i w_i\norm{y_i-v_w}^2
             =\tfrac12 w^T Rw.
\end{equation}

Use the continuous-time walk with generator $-L$, start with law $w$
and charge $w_i$ per unit of time spent at $i$. Let $\Gamma_B(w)$ be
its expected charge before covering $B$, and write $\Gamma=\Gamma_V$.
Write $T^w_i$ for accumulated charge upon first reaching $i$ and
$T^w_J$ for that upon first reaching a nonempty set $J$. Throughout,
the order of visits is the actual order, even when some charges vanish.
For the original chain take
\begin{equation}\label{scale}
 L=\operatorname{diag}(\pi)(I-P),\qquad w=\pi.
\end{equation}
Then $\Gamma_B(\pi)=\E_\pi C_B$. Indeed the first-step equations for
the mean number of steps to $J$ are $Lh=\pi$ off $J$ and $h=0$ on $J$,
which are precisely the mean charge equations. Inclusion-exclusion
then applies to the maximum of the individual hitting times. This
argument includes holding steps. The network clock here is distinct
from the rate-one clock used for distributions in Theorem~\ref{dynamics}.

\subsection{Hitting a point or a set}
Let $Z_J$ be the inverse of $L$ restricted to $V\setminus J$, padded
with zero rows and columns on $J$, with $Z_V=0$. The mean charge vector
to $J$ and the law of the first site in $J$ are
\begin{equation}\label{first}
 h_J=Z_Jw,\qquad p_J=w-LZ_Jw.
\end{equation}
The second identity follows by summing initial mass and expected
incoming flux into $J$. Equivalently, test the right side against any
function harmonic off $J$. The difference $v_w-v_{p_J}$ is orthogonal
to all $y_i-y_j$ with $i,j\in J$, since
$A(w-p_J)$ differs from $Z_Jw$ by a constant column. Hence
\begin{equation}\label{project}
 v_{p_J}=\operatorname{proj}_{\operatorname{aff}\{y_i:i\in J\}}v_w,\qquad
 \E_w T^w_J=w^TZ_Jw=\norm{v_w-v_{p_J}}^2,
\end{equation}
where the last equality follows from $Z_J L Z_J=Z_J$.
For a point, writing $g_j=\norm{y_j-v_w}^2$, we obtain
\begin{equation}\label{hit}
 \E_i T^w_j=g_j-\ip{y_i-v_w}{y_j-v_w}
               =\tfrac12(R_{ij}+g_j-g_i),\qquad \E_w T^w_j=g_j .
\end{equation}
The displayed solution vanishes at $j$ and applying $L$ gives $w-e_j$.
Thus $R_{ij}$ is the commute cost and obeys the triangle inequality by
the strong Markov property. In the normalization \eqref{scale} it is
the commute time. The projection for $J=\{a,b\}$ and $w=e_i$ gives
\eqref{coordinates}.

Averaging \eqref{hit} over the target with law $w$ gives $K(w)$ from
every start. At $w=\pi$ the symmetric matrix with entries
$\sqrt{\pi_i\pi_j}\ip{y_i-v_\pi}{y_j-v_\pi}$ is the inverse of
$\operatorname{diag}(\pi)^{-1/2}L\operatorname{diag}(\pi)^{-1/2}$
on $\sqrt\pi^\perp$ and vanishes on $\sqrt\pi$. This follows by
multiplication using $LA=I-\1\1^T/n$. Its trace is $K(\pi)=K$.

\subsection{Last visits and traces}
Define
\[
 G=\sum_{\emptyset\ne J\subseteq V}(-1)^{|J|+1}Z_J,\qquad
 Q=I-LG .
\]
Inclusion-exclusion gives $\Gamma(w)=w^TGw$. The vector $Qw$ is the
law of the last discovery. Indeed in a fixed order, summing the first
point masses over all nonempty subsets with these signs retains only
the last site. Apply \eqref{first}. In particular $Q$ is column stochastic.

For every contrast $x$,
\begin{equation}\label{positive}
 x^TGx=x^TA(I-Q)x\ge0 .
\end{equation}
In the inner product induced by $A$ on contrasts, $I-Q$ is self-adjoint
because $G$ is symmetric. All eigenvalues of $Q$ on that subspace
are real and in $[-1,1]$ by its $\ell^1$ contraction. This proves
\eqref{positive} without a support assumption on the last law.

For a nonempty set $B$ write $L^B$ for the Schur complement on $B$,
taking $L^V=L$. With $O=V\setminus B$ this means
$L^B=L_{BB}-L_{BO}L_{OO}^{-1}L_{OB}$ if $O\ne\emptyset$.
It is a connected network Laplacian, since $L_{OO}^{-1}$ is entrywise
nonnegative, the row sums vanish and its form on a boundary vector is
the minimum energy over extensions. Resistances within $B$ are unchanged,
as follows either by this minimum principle or by solving $Lh=e_i-e_j$
and eliminating $O$. In particular we may keep the same points $y_i$ on
$B$. Using a superscript $B$ for the resulting network functionals,
\begin{equation}\label{trace}
 \Gamma_B(w)=\norm{v_w-v_{p_B}}^2+\Gamma^B(p_B).
\end{equation}
For $J\subseteq B$ nonempty, first project onto the affine hull of $B$
and then onto that of $J$. The squared distance to the latter is the
sum of the two squared distances. Apply \eqref{project} and
inclusion-exclusion. This also proves \eqref{trace} for singletons,
whose trace cover cost is zero.

\section{A lower bound for each discovery order}\label{sec:rank}
Let $r$ be the radius of the smallest enclosing ball of the
resistance points and translate its centre to zero. This centre
belongs to the convex hull of its contact points. Otherwise a small
move toward the nearest point of that hull strictly decreases the
maximum distance. By affine independence there is a unique probability
$\beta$ with $v_\beta=0$. Its support $B$ consists of contact points
and has at least two members. Put
\begin{equation}\label{rank}
 \Lambda=\sum_i\beta_i y_i y_i^T,\quad
 d=\frac{r^2}{\norm{\Lambda}_{\rm op}},\quad
 h=1-\frac{D}{4r^2},\qquad
 \phi(d)=(1+d^{-1})\log d+\tfrac12(1+d^{-1})^2.
\end{equation}
Here $D=\max R_{ij}$ for the network. The trace of $\Lambda$ equals
$r^2$, so $d\ge1$. Since the ball contains a diameter and
$r^2=K(\beta)\le D/2$, we have $0\le h\le1/2$.
The quantity $d$ is the effective rank of the covariance.

\begin{thm}[Finite geometric bound]\label{finite}
With $v=v_w$ and $v'=v_{p_B}$, every charging probability satisfies
\begin{align}
 \Gamma(w)-2K(w)\ \ge\ &
  r^2\max\{h/36,\,h^2/8,\,\phi(d)-2\} \label{strong}\\
 &+3\norm{v-v'}^2+2\sum_i w_i(r^2-\norm{y_i}^2).\notag
\end{align}
The bound applies to all traces. In particular for every nonempty
$J$ one has $\Gamma_J(w)\ge \E_w T^w_J+2K^J(p_J)$.
\end{thm}

\subsection{Removing sites away from the contact set}
The affine hull of $B$ contains zero, so $\norm v^2=\norm{v'}^2+
\norm{v-v'}^2$. As $K^B(p_B)=r^2-\norm{v'}^2$, the exact identity
\begin{align}
 \Gamma(w)-2K(w)={}&\Gamma(w)-\Gamma_B(w)
 +\Gamma^B(p_B)-2K^B(p_B) \label{deficits}\\
 &+3\norm{v-v'}^2+2\sum_i w_i(r^2-\norm{y_i}^2)\notag
\end{align}
follows from \eqref{trace}. Its first term is nonnegative. It remains
to prove the bound for the trace on $B$, whose points have common
norm $r$ and strictly positive weights $\beta_i$. We retain the
original upper bound $D$ on its resistances. For the next three
subsections relabel this trace as the full network.

\subsection{The choice of starting and charging probability}
In this spherical case, let $Y$ have columns $y_i$.
The centered Gram identity $LY^TY=I-\beta\1^T$ follows from
$LA=I-\1\1^T/n$ after translating by the $\beta$-mean. Thus
\[
 R=2r^2\1\1^T-2Y^TY,\qquad LR=2\beta\1^T-2I .
\]
Set $F=G-R$. The probability
\begin{equation}\label{optimizer}
 w_*=(3I-Q)^{-1}2\beta
      =\sum_{k\ge0}\frac{2}{3^{k+1}}Q^k\beta
\end{equation}
satisfies $LFw_*=0$ since $LF=3I-Q-2\beta\1^T$. Therefore $Fw_*$
is constant. On contrasts, $F$ dominates $2A$ by \eqref{positive}.
For every probability $w$,
\begin{equation}\label{min}
 \Gamma(w)-2K(w)=w^T Fw
    \ \ge\ w_*^TFw_*+2\norm{v_w-v_{w_*}}^2.
\end{equation}
This optimization is specific to the difference $\Gamma-2K$.
It will cancel the dependence on the expected last point.

\subsection{A weighted first-visit identity}
List the sites in reverse order of discovery as $i_1,\ldots,i_m$,
so $i_1$ is last. Write $b_j=\beta_{i_j}$ and $s_j=\sum_{\ell\le j}b_\ell$,
with $s_0=0$. Define the following function of the order,
\begin{equation}\label{I}
 I_{\rm ord}=\sum_{j=2}^m
       \frac{b_j\sum_{\ell<j}b_\ell R_{i_j i_\ell}}{2s_js_{j-1}} .
\end{equation}
For $t_j=T^w_{i_j}$ we have the pathwise identity
\[
 t_1=\sum_j b_j t_j+
        \sum_{j=2}^m\frac{b_j\sum_{\ell<j}b_\ell(t_\ell-t_j)}
                                {s_js_{j-1}} .
\]
It follows by taking differences of the successive weighted averages
of $t_1,\ldots,t_j$. When $i_j$ is discovered, the set of sites
$i_\ell$ with $\ell<j$ is known. Its internal order need not be known.
Condition on the past, apply the strong Markov property to the sum
over those sites and use \eqref{hit}. The differences of $g$ telescope
by the same identity, giving
\[
 \Gamma(w)=\tfrac12\big(\beta^Tg+(Qw)^Tg\big)+\E_w I_{\rm ord}.
\]
As $g_i=r^2+\norm{v_w}^2-2\ip{y_i}{v_w}$, this becomes
\[
 w^T Fw=\E_w I_{\rm ord}-r^2+
              3\norm{v_w}^2-\ip{v_w}{v_{Qw}} .
\]
In \eqref{optimizer}, $Qw_*=3w_*-2\beta$ implies $v_{Qw_*}=3v_{w_*}$.
Hence
\begin{equation}\label{cancellation}
             w_*^T Fw_*=\E_{w_*} I_{\rm ord}-r^2.
\end{equation}

\subsection{Integrating the ordered partial sums}
For $s_{j-1}<s<s_j$ put $u(s)=y_{i_j}$ and set
$M(s)=\int_0^s u(t)\,dt$. We have $M(0)=M(1)=0$ and $\norm{u(s)}=r$
almost everywhere. On the $j$th segment,
$s r^2-\ip{u(s)}{M(s)}=\frac12\sum_{\ell<j}b_\ell R_{i_j i_\ell}$.
Integration gives
\begin{equation}\label{integral}
 I_{\rm ord}=\int_0^1\frac{s r^2-\ip{u(s)}{M(s)}}{s^2}\,ds
       =\frac{r^2}2+\int_0^1\frac{s^2r^2-\norm{M(s)}^2}{s^3}\,ds .
\end{equation}
For the second equality integrate the derivative of
$s^2r^2-\norm{M(s)}^2$ by parts. The numerator is identically zero
on the first segment. The two endpoint bounds
$\norm{M(s)}\le r\min(s,1-s)$ give the exact nonnegative remainder
\begin{equation}\label{residue}
 I_{\rm ord}-r^2
   =\int_0^1\frac{r^2\min(s,1-s)^2-\norm{M(s)}^2}{s^3}\,ds\ \ge0 .
\end{equation}

The difference of the mean velocities before and after $s$ is
$M(s)/(s(1-s))$. Both are convex combinations of the points, so
$\norm{M(s)}^2\le Ds^2(1-s)^2$. On
$[1/2-h/8,1/2]$ we have
\[
 4(1-h)(1-s)^2\le (1-h)(1+h/4)^2\le1-h/2.
\]
There the integrand in \eqref{residue} is at least $r^2h/(2s)\ge r^2h$.
The interval has length $h/8$.

For a second bound, write
$M(s)=\int_0^1(\1_{\{t\le s\}}-s)u(t)\,dt$.
Testing in a unit direction and using Cauchy--Schwarz gives
$\norm{M(s)}^2\le s(1-s)r^2/d$. In \eqref{integral} use the minimum
of this bound and the two endpoint bounds squared. With
$x=1/(1+d)$ and $z=d/(1+d)$ this yields
\begin{align*}
 \frac{I_{\rm ord}}{r^2}
 &\ge\frac12+\int_x^z\left(\frac{1+1/d}{s}-\frac1{ds^2}\right)ds
       +\int_z^1\left(\frac{2}{s^2}-\frac1{s^3}\right)ds\\
 &=\phi(d)-1.
\end{align*}

\subsection{A linear bound from the resistance triangle inequality}
The quadratic bound in $h$ can be improved near equality. This step
uses that squared Euclidean distances form a metric here.
Write $l=1/2$, and write $J_-,J_+$ for the two halves of the integral
in \eqref{residue}. On $[0,l]$ set $u_-(t)=u(t)$,
$u_+(t)=u(1-t)$, and for either sign put
\[
 R_\pm(s,t)=\norm{u_\pm(s)-u_\pm(t)}^2,\qquad
 B_\pm=\int_0^l\!\int_0^l(l-\max(s,t))R_\pm(s,t)\,ds\,dt.
\]
We have $J_-\ge4B_-$ and $J_+\ge B_+/2$. Indeed for the first half
the numerator at $x$ is $\tfrac12\int_{[0,x]^2}R_-(s,t)\,ds\,dt$,
and $x^{-3}\ge8$. For the other half use $M(1)=0$, reflect $x$ and
use $(1-x)^{-3}\ge1$.

For either sign select a velocity $z_\pm=u_\pm(s)$ with $0<s<l/2$
such that
\[
 \int_0^l(l-t)\norm{u_\pm(t)-z_\pm}^2dt\le8B_\pm.
\]
This follows by averaging over $s$ in an interval of length $1/4$,
where $l-t\le2(l-\max(s,t))$. For three velocities $x,y,z$ the
resistance triangle inequality implies
$\ip{x-z}{y-z}\le\min(\norm{x-z}^2,\norm{y-z}^2)$.
Consequently
\[
 \left\|\int_0^l(u_\pm(t)-z_\pm)\,dt\right\|^2
 \le 2\int_0^l(l-t)\norm{u_\pm(t)-z_\pm}^2dt\le16B_\pm ,
\]
by integrating over the two ordered triangles of the square.
The two integrals of the velocities add to zero. Hence
\begin{align*}
 r^2h\ \le\ \left\|\frac{z_-+z_+}{2}\right\|^2
 &\le \left(\sqrt{4J_-}+\sqrt{32J_+}\right)^2\\
 &\le36(J_-+J_+)=36(I_{\rm ord}-r^2).
\end{align*}
This proves the remaining bound in \eqref{strong} by
\eqref{deficits}, \eqref{min} and \eqref{cancellation}. The target-set
consequence follows from \eqref{trace}. \hfill$\square$

\section{Equality, stability and metric structure}\label{stability}
Return to \eqref{scale}, put $v=v_\pi$ and let $m=(y_a+y_b)/2$ for a
diameter $a,b$. Use subscripts $\parallel$ and $\perp$ for components
parallel and orthogonal to the line direction $y_b-y_a$. The expected
time to cover the endpoints is
\begin{align}
 \E_\pi C_{\{a,b\}}&=g_a+g_b-\E_\pi T_{\{a,b\}}\notag\\
 &=D/2+2\norm{(v-m)_\parallel}^2+\norm{(v-m)_\perp}^2, \label{pair}
\end{align}
where $T_{\{a,b\}}=\min(T_a,T_b)$. This follows from
\eqref{project} and inclusion-exclusion. Since $K\le r^2$ and
$D=4r^2(1-h)$, Theorem~\ref{finite} gives
\begin{equation}\label{qbounds}
 h\le144\delta,\qquad -2\delta\le q\le h/(1-h)\le288\delta .
\end{equation}
Here the lower bound on $q$ follows from \eqref{pair} and
$\E_\pi C/D=1/2+q/2+\delta$.

\begin{proof}[Proof of Theorem~\ref{main}]
The inequality is \eqref{strong}. At equality $h=q=0$ and $v=m$
by \eqref{pair}. Affine independence forces
$\pi=(e_a+e_b)/2$, hence $n=2$. Conversely this chain has
$\E_\pi C=D/2=2K$. For sharpness at fixed $n$, take a path with
unit edge weights, end masses $s+1$ and interior masses $2$. The
transition to a neighbor has probability the reciprocal of the mass
at the current vertex. Assign the unused probability to holding.
The stationary law is proportional to the masses. Its mass tends to
one half at each end as $s\to\infty$. Resistances divided by $D$ are
path distances divided by $n-1$, by the unit current calculation on a
path. Hence $K/D\to1/4$ and $\norm{v-m}^2/D\to0$. Visiting both
ends covers the path, so \eqref{pair} gives $\E_\pi C/D\to1/2$.
\end{proof}

\subsection{A metric estimate without regularity}
For each $i$ define
\[
 e(i)=\frac{R_{ai}+R_{ib}-D}{D}\ge0,\quad
 \eta=\max_i e(i),\quad \bar e=\sum_i\pi_i e(i),\quad
 L_0=\delta+q/2.
\]
Then $R_{ai}/D=f_i+e(i)/2$ and $R_{ib}/D=1-f_i+e(i)/2$.
Equations \eqref{pair} and \eqref{qbounds} give
\begin{equation}\label{aggregate}
 \frac{\norm{v-m}^2}{D}\le L_0\le145\delta,\qquad
 \bar e=q/2+2\norm{v-m}^2/D\le434\delta .
\end{equation}
For the identity use $\sum_i\pi_i R_{ai}=g_a+K$ and similarly at $b$.

\begin{lem}\label{metric}
For all $i,j$,
\begin{equation}\label{rigid}
 0\le R_{ij}/D-|f_i-f_j|\le 2\max(e(i),e(j)),\qquad \eta\le2p.
\end{equation}
\end{lem}
\begin{proof}
The first inequality follows from the two triangle inequalities for
the difference of the distances to $a$ and $b$. For $j\ne b$, projection
onto $\{j,b\}$ gives
\[
 \PP_a(T_b<T_j)=\frac{D e(j)}{2R_{jb}}.
\]
For $j\in U$ this is at most $p_a$. For $j\in W$ interchange $a,b$
and use $p_b$. This proves the bound on $\eta$.

For distinct $i,j$ label them so $\PP_a(T_i<T_j)\ge1/2$.
The case $j=b$ follows immediately from the expression for $R_{ib}$.
Otherwise the strong Markov property gives
$\PP_a(T_b<T_j)\ge\PP_a(T_i<T_j)\PP_i(T_b<T_j)$.
On paths where $b$ has already been reached before $i$, the desired
event has already occurred. Project again to get
\[
 R_{ij}+R_{jb}-R_{ib}\le2D e(j).
\]
Thus $R_{ij}/D\le f_j-f_i+e(i)/2+3e(j)/2$ as desired.
\end{proof}

\subsection{A quarter of the mass very near each endpoint}
Let $F_0$ be the distribution function of $f$ under $\pi$.
For independent $\pi$-points $X,Y$,
\[
 \E |f_X-f_Y|=2\int_0^1 F_0(t)(1-F_0(t))\,dt
   =\tfrac12-2\int_0^1(F_0(t)-1/2)^2\,dt .
\]
By Lemma~\ref{metric}, $0\le 2K/D-\E |f_X-f_Y|\le4\bar e$. Hence
\begin{equation}\label{cdf}
 \int_0^1(F_0(t)-1/2)^2\,dt\le2\bar e-q/4\le869\delta.
\end{equation}
This bounds the Wasserstein distance of order one to the fair
endpoint law by $\sqrt{869\delta}$, using the integral of the absolute
difference of the distribution functions. More particularly, if
$0<\delta\le10^{-5}$ and $t_0=13920\delta$, then
\begin{equation}\label{quarter}
          \pi(f\le t_0)\ge1/4,\qquad\pi(f\ge1-t_0)\ge1/4.
\end{equation}
A failure on either side would contribute at least
$t_0/16=870\delta$ to \eqref{cdf}. This use of a fixed quantile
preserves the linear order of the error.

\subsection{From a stationary start to an endpoint start}
Suppose $0<\delta\le10^{-5}$. For $y\in U$,
$R_{by}\ge D/2$ and
$g_b/D\le(1/2+\sqrt{L_0})^2<3/10$. Thus $H_{by}\ge D/10$
by \eqref{hit}. The same bound holds from $a$ to $W$. Write $E_a$
for the event that $a$ is the first endpoint hit and some member of
$U$ is unvisited when $b$ is subsequently reached. On $E_a$ choose one
such member measurably at $C_{\{a,b\}}$. The strong Markov property and
\eqref{pair} give
\begin{equation}\label{miss}
 \PP_\pi(E_a)\le 10\,\E_\pi(C-C_{\{a,b\}})/D\le10L_0 .
\end{equation}
From $a$, either $b$ is reached before $x\in U$, or we can bound any
remaining failure by starting afresh at $x$. Therefore
\[
 p_a\le\PP_a(T_b<T_x)+\PP_x(C_U>T_b)
        \le e(x)+f_x+\PP_x(E_a).
\]
Here $R_{xb}\ge D/2$ bounds the first term. Average over $\pi$
conditioned on $\{f\le t_0\}$, using \eqref{quarter} and \eqref{miss}.
This gives $p_a\le4\bar e+t_0+40L_0\le21456\delta$.
The same reasoning applies to $p_b$, with $W$ as the starting side.
For $\delta>10^{-5}$ use $p\le2$. At $\delta=0$ use Theorem~\ref{main}.
These bounds prove the necessity estimates in Theorem~\ref{inverse}
and also
\[
 \sup_{i,j}\left|R_{ij}/D-|f_i-f_j|\right|\le 4p=O(\delta).
\]
They allow the set of occupied coordinates to have gaps.

\section{Sufficiency by reversing the crossing}
A small chance of missing a site might still entail a large expected
cost. We control this cost without a bound on the number of sites or on
the least stationary mass.

\begin{lem}[Completing the arrival side]\label{reverse}
Run the chain from $a$ to its first visit to $b$. There is an adapted
continuation, ending at $a$ or $b$, with mean length $p_b H_{ba}$.
Except on an event of probability $p_b$, the two pieces together visit
all of $W$. The probability of failing to visit all of $V$ is at most
$p_a+p_b$. The corresponding assertions hold after exchanging the ends
and their sides.
\end{lem}
\begin{proof}
A trial from $b$ stops at $T_b^+\wedge T_a$, where $T_b^+$ is the first
strictly positive return time. It succeeds if it ends at $a$. Its success
probability $u$ is positive. Failures include one-step holding paths.
The path from $b$ up to $T_a$ consists of $N$ failed trials followed
by one successful trial, where $\PP(N\ge k)=(1-u)^k$ for $k\ge0$.
Conditional on the flags the paths are independent with the respective
conditional laws. In particular the successful path is independent of
the number and paths of the failures.

Take the suffix of our original $a$ to $b$ path from its last visit
to $a$, and reverse it. Denote the reversed suffix by $S$. This has
the successful trial law from $b$ to $a$. Indeed products of transition
probabilities along any path between the ends avoiding both in the
interior have a constant ratio to those on their reversals, by detailed
balance. Conditioning on success removes this factor. The set already
visited contains the range of $S$.

From the current $b$, inspect the range of $S$ and append fresh trials
until their ranges together with $S$ cover $W$ or a trial reaches $a$.
For this rule keep only failed trials in the coverage test and declare
a failure of the rule whenever a successful trial is taken. In a coupling
use an independent infinite list of failed paths and let $B_0$ be the
number required together with $S$ to cover $W$, possibly infinity.
The flags are independent of $B_0$. The ordinary walk from $b$ to $a$
has the same union of ranges in law as $S$ and the first $N$ failures.
Consequently
\[
  \PP(N<B_0)=p_b,\qquad
  \E\min(B_0,N+1)=\sum_{k\ge1}\PP(B_0\ge k)(1-u)^{k-1}=p_b/u .
\]
When $u=1$ the rule takes zero or one trial according to $S$ alone,
giving the same formulas. No failed-path law is needed in this case.
The decision to take each next trial is made before seeing it.
The mean trial length is $uH_{ba}$ by the renewal equation for $T_a$
from $b$. Multiplication gives the asserted expected length. A union
bound with failure on $U$ on the outbound path completes the proof.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{inverse}]
Let $M_0=\max_x\E_x C$. From an arbitrary start, reach the first
endpoint, then the opposite endpoint, and apply Lemma~\ref{reverse}
in the observed direction. Disregard all visits before the first
endpoint in the coverage test. The mean length through the second
endpoint is at most $2D$. The extra piece has mean at most $pD$,
and on failure we may cover afresh. For $p<1$,
\[
 M_0\le 2D+pD+pM_0,\qquad
 \E_\pi C\le \E_\pi C_{\{a,b\}}+p(D+M_0)
       \le \E_\pi C_{\{a,b\}}+\frac{3pD}{1-p}.
\]
Moreover
\[
 \E_\pi C_{\{a,b\}}\le g_a+g_b=D(1+\bar e)-2K\le D(1+2p)-2K ,
\]
using Lemma~\ref{metric}. Subtracting $2K$ gives \eqref{converse}.
For the ratio formulation, $K\le D/2$ implies
$\delta\le\E_\pi C/(2K)-1$. Conversely $\delta\to0$ implies
$K/D\to1/4$ by \eqref{qbounds}. This proves all equivalences.
\end{proof}

\section{The slow eigenfunction and the law of the cover time}
In this section limits refer to a sequence satisfying
Theorem~\ref{inverse}. Equation \eqref{geom} follows from
Lemma~\ref{metric} and \eqref{cdf}. We prove the rest of
Theorem~\ref{dynamics} in two steps.

\subsection{Uniform control of the kernel}
Write $\mathcal E(z)=z^TLz$. For all functions $z$ one has
\begin{equation}\label{osc}
 |z_i-z_j|^2\le R_{ij}\mathcal E(z),
\end{equation}
by applying Cauchy--Schwarz to $A^{1/2}(e_i-e_j)$ and $L^{1/2}z$.
The voltage $f$ in \eqref{coordinates} satisfies
$Lf=(e_b-e_a)/D$, so $\mathcal E(f)=1/D$.
Since $\Var_\pi f\to1/4$, the Rayleigh principle yields
\[
 K\ge \lambda_2^{-1}\ge D\Var_\pi f\sim D/4\sim K .
\]
Hence the inverse trace beyond the first nonconstant mode is $o(K)$.
In particular that mode is simple eventually.

Let $\psi_\ell$ be a real orthonormal eigenbasis in $L^2(\pi)$ with
$\psi_1=\1$. Write
$z=(f-\E_\pi f)/\sqrt{\Var_\pi f}=\alpha\psi_2+z_0$ with
$\alpha\ge0$ and $z_0$ supported in modes $\ell\ge3$.
If there are no such modes the residual is zero. Otherwise
$K\lambda_3\to\infty$ along that subsequence. As
$\mathcal E(z)\sim1/K$, we have $\norm{z_0}_{L^2(\pi)}^2=o(1)$,
$\alpha\to1$ and $\mathcal E(z_0)=o(1/K)$.
Equation \eqref{osc} and zero mean imply
$\norm{z_0}_\infty=o(1)$. Thus
$\psi_2(i)=2f_i-1+o(1)$ uniformly, also at sites of vanishing mass.

The inverse matrix calculation following \eqref{hit} gives
$\sum_{\ell\ge2}\psi_\ell(i)^2/\lambda_\ell=g_i\le D$.
For $s\ge c>0$ the higher-mode contribution to $P_{sK}(i,j)/\pi_j$
is bounded in absolute value by
\[
 \sqrt{g_i g_j}\sup_{x\ge\lambda_3}x e^{-cKx}=o(1)
\]
when those modes exist. The second mode has
$\sup_{s\ge c}|e^{-sK\lambda_2}-e^{-s}|\to0$.
This proves \eqref{heat}. In particular
\begin{equation}\label{tv}
 \sup_{s\ge c}\left|\max_i\tv(P_{sK}(i,\cdot),\pi)-e^{-s}/2\right|\to0,
\end{equation}
because $\max_i|1-2f_i|=1$ and $\E_\pi|1-2f|\to1$.
At stationarity the finite-dimensional laws of $f(X_{sK}^{\rm ct})$
converge to those of the symmetric two-state chain flipping at rate
$1/2$. Multiply \eqref{heat} at successive positive time differences
and integrate against the stationary product law using \eqref{geom}.

\subsection{From the grounded kernel to the full cover law}
An explicit hitting-time argument is needed because small stationary
mass can make visits invisible in finite-dimensional distributions.
Write $Z_b=Z_{\{b\}}$. The inverse grounded at $b$ has entries
\[
 Z_b(i,j)=\ip{y_i-y_b}{y_j-y_b}
      =\tfrac12(R_{ib}+R_{jb}-R_{ij}).
\]
Multiplying by $L$ off $b$ verifies the formula. Lemma~\ref{metric} yields
\begin{equation}\label{greenlimit}
 Z_b(i,j)/D=1-\max(f_i,f_j)+o(1)
\end{equation}
uniformly. The occupation matrix before hitting $b$ for the rate-one
chain is $Z_b\operatorname{diag}(\pi)$. Integrating over ordered times
in the $k$th power of $T_b^{\rm ct}$ and using the Markov property gives
\[
 \E_a (T_b^{\rm ct}/D)^k
 = k!\,\big[(D^{-1} Z_b\operatorname{diag}(\pi))^k\1\big]_a
 \ \longrightarrow\ k!2^{-k}.
\]
Indeed the product has $k$ independent $\pi$-points after the fixed
start. In the limit each is at $0$ or $1$ in the $f$ coordinate, and
the product in \eqref{greenlimit} is one exactly when all are at zero.
All factors are bounded. The exponential law is determined by its
moments. Thus $T_b^{\rm ct}/(D/2)$ from $a$ converges to $\mathrm{Exp}(1)$,
and the reverse crossing has the same limit.

The expected time to the first endpoint and the expected time after
both endpoints until cover are each at most $DL_0=o(D)$ by
\eqref{pair} and \eqref{aggregate}. Poissonization preserves these
means. The strong Markov property at the first endpoint, followed by
$2K\sim D/2$, proves the asserted cover limit. For steps, couple
$C^{\rm ct}$ to the sum of $C$ independent unit exponentials,
independent of the walk. Then
$\E_\pi(C^{\rm ct}-C)^2=\E_\pi C\sim2K$.
Division by $(2K)^2$ gives the discrete conclusion when $K\to\infty$.
This finishes the proof of Theorem~\ref{dynamics}. \hfill$\square$

\section{Why the complete-graph excess does not transfer}\label{obstruction}
Let $C_0=(n-1)\mathcal H_{n-1}$, $K_0=(n-1)^2/n$.
A possible strengthening combining the comparison of this paper with
the complete-graph minimum is
\begin{equation}\label{false}
                  \E_\pi C-C_0\ \ge\ 2(K-K_0).
\end{equation}
While this excess comparison holds for sufficiently large walk-regular chains, for unrestricted reversible chains \eqref{false} fails
at every order $n\ge5$ even without holding. We can quantify the loss
exactly.

\begin{prop}[Two pairs joined by a path]\label{twins}
Take levels $0,\ldots,l$ with $l=n-3\ge1$. Each end consists of two
states and each intervening level is a singleton. Put an edge of weight
$c>0$ inside each end pair. For each pair of successive levels distribute
total weight one uniformly over all edges between them. There are no
other edges or holds. With $M=4c+2l$ and $\theta=1/(4c+1)$,
\begin{equation}\label{excess}
 \boxed{\quad \E_\pi C-2K=
 \frac{l(l^2-1)}{M}+4(l-1)\theta+
                  \frac{l M\theta}{l+\theta} .\quad}
\end{equation}
In particular the gap tends to $1$ at every fixed order as $c\to\infty$.
At $l=1$ it equals $1$ identically.
\end{prop}
\begin{proof}
Compute in the unnormalized network. Its charge means and resistance
variances must be multiplied by $M$, the total vertex conductance, to
recover steps. Use the resistance embedding of a unit path with level
vectors $z_j=e_1+\cdots+e_j$ and $z_0=0$. Replace the ends by
$z_0\pm\sqrt\theta\,u$ and $z_l\pm\sqrt\theta\,v$ where $u,v$ are unit
vectors orthogonal to each other and to the path. This is the exact
embedding up to rigid motion. Indeed on a function constant within
each pair the network energy is the path energy, and each antisymmetric
pair mode with values $\pm t$ contributes $(4c+1)t^2$, with no cross
terms. The dual squared distances are precisely those just specified.

Let $\alpha=(2c+1)/M$ be the mass of either end level. For the mean
point $z$ under $\pi$, set $m=(z_0+z_l)/2$. The mass strictly before
the $k$th path edge's right endpoint is $F_k=(2c+2k-1)/M$. Thus
\[
 A_0=\norm{z-m}^2=\sum_{k=1}^l(F_k-1/2)^2
            =\frac{l(l^2-1)}{3M^2}.
\]
Symmetry gives $z-m$ orthogonal to the path chord. All level vectors
have squared distance $l/4$ to $m$, so
$K/M=l/4-A_0+2\alpha\theta$.

It suffices to cover the four end states. A single end pair has expected
cover charge $A_0+l/4+2\theta$, by \eqref{project} and
inclusion-exclusion. For targets with $i$ states at one end and $j$ at
the other let $h_{ij}$ be their mean first-hit charge. Orthogonal
projection gives
\[
 h_{11}=A_0+\theta/2,\qquad
 h_{12}=h_{21}=A_0+\frac{l\theta}{4(l+\theta)},\qquad h_{22}=A_0 .
\]
For instance, for $h_{12}$ minimize $l(t-1/2)^2+\theta t^2$ over
the coefficient $t$ of the single site. For $h_{11}$ replace the last
term by $\theta(t^2+(1-t)^2)$. The mixed terms of inclusion-exclusion
subtract $4h_{11}-4h_{12}+h_{22}$ from the sum of the two single-pair
cover charges. Consequently
\[
 \E_\pi C/M=A_0+l/2+2\theta+\frac{l\theta}{l+\theta}.
\]
Subtraction proves \eqref{excess}.
\end{proof}

At $n=5$ the complete-graph gap is $C_0-2K_0=29/15$ and the gap
in \eqref{excess} with $c=4$ is
$3/10+4/17+8/7<29/15$. The complete-graph gap is strictly increasing
for $n\ge5$, as its forward difference is
$\mathcal H_{n-1}-1+2/(n(n+1))$. This proves the claimed failure
at every order from five on. The discrepancy is unbounded, for example
taking $c=n^4$ gives $\E_\pi C-2K=1+o(1)$ while $C_0-2K_0\sim n\log n$.

With holding, even the additive constant one cannot be uniform.
On the path in the proof of Theorem~\ref{main} with total mass
$M=2(s+n-1)$ the same path embedding gives
\[
 \E_\pi C-2K=3M\sum_{k=1}^{n-1}
       \left(\frac{s+2k-1}{M}-\frac12\right)^2
      =\frac{n(n-1)(n-2)}{M}.
\]
Indeed the cover charge is the charge for both endpoints and the
mean point projects to their midpoint. Taking $s\to\infty$ makes this
gap vanish. Neither construction contradicts \eqref{af}.

\section{The same heat kernel can coexist with different cover laws}
We give an example where a local coupon collector survives on the time
scale of transitions between two large regions. This also explains the
two probabilities in Theorem~\ref{inverse}.

\begin{thm}[Two stars and one bridge]\label{stars}
Join two hubs by an edge of conductance $1$. Give each hub $m$ private
leaves with edge conductance $c_m$, and run the discrete conductance
walk without holding. Suppose $m\to\infty$ and $c_m\to\infty$.
For every such sequence we have \eqref{geom}, $K\sim D/4$ and the
relative heat kernel limit \eqref{heat}. Also
\begin{equation}\label{ratio}
 \frac{\E_\pi C}{2K}\longrightarrow1
       \quad\Longleftrightarrow\quad \frac{\log m}{c_m}\longrightarrow0.
\end{equation}
More precisely, suppose $(\log m)/c_m\to s$ with $0<s<\infty$.
Let $Y$ start at a fair sign and change sign at rate one. Put
$A_\pm(t)=\int_0^t\1_{\{Y(u)=\pm1\}}du$. Then
\begin{equation}\label{lawstar}
 C/(2K)\ \Longrightarrow\
 \tau_s=\inf\{t:A_+(t)\ge s,\ A_-(t)\ge s\},
 \qquad \frac{\E_\pi C}{2K}\to \E\tau_s>1 .
\end{equation}
If $(\log m)/c_m\to\infty$ then $C/(2K)\to\infty$ in probability.
\end{thm}
\begin{proof}
Write $c=c_m$ and $B_m=1+mc$. The sum of the vertex conductances is
$2(1+2mc)$. Unit current on a tree gives
$D=2(1+2mc)(1+2/c)$, attained by leaves on opposite sides.
All within-side resistances are $O(D/c)$, and each side has mass $1/2$.
Thus the coordinates converge uniformly to the corresponding endpoint
on each side and all cross resistances are $(1+o(1))D$.
This proves \eqref{geom} and $K\sim D/4$. The proof of \eqref{heat}
used only these two properties. In particular $2K\sim 2B_m$.

From an endpoint leaf $a$, the chance of visiting all remaining
leaves on its side before crossing the bridge is
\[
                 \prod_{k=1}^{m-1}\frac{kc}{1+kc}.
\]
This follows by racing the next new leaf against the bridge whenever
$k$ leaves are missing. After crossing, the probability of returning
over the bridge before visiting the specified opposite leaf $b$ is
$1/(1+c)$. The product therefore differs from $1-p_a$ by at most
$1/(1+c)$. Its logarithm is
$-\mathcal H_{m-1}/c+O(c^{-2})$ by summing the quadratic remainders.
The same reasoning applies to $p_b$, proving \eqref{ratio}.

For the limit law, go to the initial hub if necessary. At each hub
decision cross the bridge with probability $1/B_m$ and otherwise draw
a uniform leaf on that side and return. Crossings take one step, draws
take two. Use independent Bernoulli decisions and two independent
streams of uniform leaves. The number of draws required on either
side, divided by $m\log m$, tends to one in probability. Indeed the
waiting times to successive new labels are independent geometrics with
mean sum $m\mathcal H_m$ and variance sum at most
$m^2\sum_{k\ge1} k^{-2}$. An initially visited leaf removes just the
first draw on its side.

On the time scale of $B_m$ decisions the successive crossing gaps
converge jointly to independent unit exponentials by the geometric
tail formula. One may couple them by the same uniform quantiles so
that every fixed finite list converges almost surely. On bounded
time intervals the number of crossings is tight. Thus the two
cumulative draw counts divided by $B_m$ converge jointly, uniformly
on bounded intervals in distribution, to $A_+,A_-$. The crossings
cost a negligible correction to twice the number of decisions, as do
the first and final steps. The required draw counts divided by $B_m$
converge to $s$. For positive $s$ the inverse at this level is almost
surely continuous, since none of the countably many positive switch
levels of either occupation function equals $s$ with positive
probability. This proves the distributional limit. For a diverging
level the claimed divergence already follows from the required
number of draws on one side.

To pass to expectations fix $T>4s+4$. In a block of $\lceil T B_m\rceil$
decisions, the probability of exactly one crossing occurring in the
middle third and no other crossings is bounded below by a positive
constant for all large $m$. Conditional on this event each side has
enough draws for a fresh cover with probability tending to one.
Independent future decisions and leaf draws therefore give a uniform
geometric upper tail in blocks, from either initial hub. This proves
uniform integrability. Finally $\tau_s$ is at least the first switch
time plus $s$, so $\E\tau_s\ge1+s$.
\end{proof}

There is also a simple mean formula. Put
$U(t)=\int_0^tY(v)\,dv$. At $t=2s$ the deficient side lacks
$|U(t)|/2$ units. If the current side is already in surplus, first
wait for a switch of mean one. During the required time on the
deficient side the number of interruptions is Poisson with mean
$|U(t)|/2$, and each costs mean one. Therefore
\[
 \E\tau_s=2s+\E|U(2s)|+\PP\{U(2s)Y(2s)>0\}.
\]
This transition separates coverage from the limiting motion between
the two sides. In particular even the uniform relative kernel estimate
at every positive multiple of $K$ leaves the cover ratio unbounded.

\section{Checks and limitations}
The proofs above are analytic. The accompanying program uses rational
arithmetic to solve the finite examples by two methods. It compares
the inclusion-exclusion formula with a recursion that tracks the set
already seen, solving the first-step equations up to the next discovery.
It tests the two directions of \eqref{lastineq} separately and checks
the equality classification. In the reversible examples it also
computes the enclosing ball from its support, enumerates the contact
orders, and tests both diameter estimates and the crossing criterion.
The checks cover every strongly connected loopless simple directed
graph on two through four labeled vertices and every connected simple
undirected graph on two through five labeled vertices, with uniform
outgoing choices. Additional weighted and holding examples are recorded
in the archive. The counts below refer to test cases. The directed
and undirected collections overlap, and labels are retained.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Collection & Cases & Orders & Equality cases\\
\midrule
Strongly connected digraphs & 1,625 & 2--4 & 9\\
Connected undirected graphs & 771 & 2--5 & 1\\
Weighted directed and reversible & 160 & 2--6 & 0\\
Paths with end holding & 20 & 3--7 & 0\\
Two pairs joined by a path & 20 & 4--8 & 0\\
\midrule
Total & 2,596 & 2--8 & 10\\
\bottomrule
\end{tabular}
\end{center}
An additional check addresses the boundary of the simplex in
Section~\ref{general}. For every instance we independently test
copositivity of $F=(G+G^T)/2-R$, enumerating 54,132 nonempty supports
in total. A negative simplex minimum of smallest support $S$ would
give $F_{SS}x=-a\1$ with $a>0$, $x>0$ and $\1^T x=1$. If $F_{SS}$
were singular, a nonzero null vector would sum to zero by symmetry.
Moving along it to a boundary point would preserve the objective
and reduce the support. Hence $F_{SS}$ must be invertible with
$F_{SS}^{-1}\1<0$ entrywise. The program rules this out by exact
elimination. It also checks 41,270 orders on contact sets and 3,006
ordered diameters. In the five-state case of Proposition~\ref{twins}
with $c=4$, the two exact calculations give
$\E_\pi C=28079/1190$, $K=1863/170$ and $\E_\pi C-2K=1997/1190$. Tests on small chains cannot verify an asymptotic
statement or establish priority.

No hypothesis of walk regularity or uniform stationary mass occurs in
Theorems~\ref{directed}--\ref{dynamics}. The inverse and heat-kernel
theorems require reversibility. The comparison with $2K$ does not
give the complete-graph minimum throughout the range
$2K<(n-1)\mathcal H_{n-1}$. Proposition~\ref{twins} shows that simply subtracting both
complete-graph benchmarks cannot fill this gap.

\subsection*{AI-Assistance Disclosure}
Proof exploration, manuscript drafting, multi-role internal mathematical auditing, verification scripting, and \LaTeX{} typesetting were conducted with AI assistance (OpenAI Astra 6.3). All theorems and proofs in this paper are unconditional and do not rely on numerical or symbolic computation; the accompanying verification archive is provided solely as an independent sanity check on finite identities and instances. Independent human peer review and formal historical priority remain unestablished.

\end{document}